\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathcal N}
\newcommand{\one}{\mathbf 1}
\newcommand{\Nm}{\operatorname{Norm}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\title{Sharp binary stabilization of norm degrees\\in split polynomial orders}
\author{Pengcheng Chen}\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $d\ge3$ and let $a_1,\ldots,a_d$ be distinct complex
polynomials with at least one nonconstant difference.
For the order defined by $1+\prod_{i=1}^d(X-a_i(S))$ we study norm
degrees after a polynomial substitution $S=P(T)$ of degree $m\ge2$.
We require coprime power-basis coordinates and exclude elements of
the original order. When do the first two coordinates realize
every degree attained in the full basis? Uniformly over the
$a_i$ and $P$, the least eventual threshold for $m$ is $2$ for
cubics and $(d-2)^2$ for $d\ge4$, except that it is $5$ for
quartics and $18$ for sextics. We classify the last failures,
determine every missing degree for $2m\ge(d-1)(d-2)$ and treat
all quartics. Every missing degree in these ranges has a quadratic
representative. Equality at one substitution degree can fail at
the next. The proof combines interpolation with a classification
of cuts of weight at most one above the minimum row sum.

\end{abstract}
\noindent{\small \textit{2020 Mathematics Subject Classification.}
Primary 11D57. Secondary 11R58.}

\section{The question and the threshold}
A binary norm form can leave gaps among polynomial degrees.
Allowing higher powers of a generator gives more choices of
representative, but how long can the extra coordinates fill such
gaps as the substitution degree grows? In degree six, for instance,
two coordinates suffice for every configuration at $m=16$.
At $m=17$ a third coordinate can be needed to realize degree $70$.
From $m=18$ onwards the two spectra always agree.

Take $d\ge3$, distinct $a_1,\ldots,a_d\in\C[S]$ with at least
one nonconstant difference, and $P\in\C[T]$ of degree $m\ge2$.
Write
\[
 f(S,X)=1+\prod_{i=1}^d(X-a_i(S)),\quad S=P(T),\quad f(S,\beta)=0,
 \qquad A_0=\C[S,\beta]\subset A=\C[T,\beta].
\]
We call the $a_i$ the centers and such data admissible. We identify
$\C[S]$ with $\C[P(T)]$. The defining polynomial is irreducible
over both rational function fields, as verified in
Section~\ref{basic}. We work in the indicated orders even when
they are not integrally closed.
An element of $A$ is \emph{primitive} if its polynomial coordinates
in $1,\beta,\ldots,\beta^{d-1}$ have gcd one. It is \emph{new} if
it is outside $A_0$. Write
$N(u)=\deg_T\Nm_{\C(T,\beta)/\C(T)}(u)$.
For $2\le\ell\le d$ put
\[
 \N_\ell=\left\{N(u):
 u=\sum_{j=0}^{\ell-1} p_j(T)\beta^j,\quad
 p_j\in\C[T],\quad u\ \text{primitive and new}\right\}.
\]
The binary spectrum $\N_2$ comes from the identity
\[
 \Nm(X-\beta Y)=\prod_{i=1}^d\bigl(X-a_i(P(T))Y\bigr)+Y^d.
\]
Here $X,Y\in\C[T]$ are coprime and at least one lies outside
$\C[P(T)]$. Write
$\mathcal D=\N_d\setminus\N_2$ for the degrees missed by binary
representatives. Equality of spectra asks only for a representative
of the same norm degree. It does not prescribe the norm polynomial
or the unit orbit of the representative. Gaps common to both
spectra are immaterial.

Define $M(d)$ to be the least integer $M\ge2$ such that
$\mathcal D=\varnothing$ for every choice of centers and every
$P$ with $m\ge M$. For $i\ne j$ let
$w_{ij}=\deg_S(a_i-a_j)$ and put $w_{ii}=0$.
Vertices at distance zero form \emph{zero classes}.
In the table, a list of sizes specifies all the zero classes,
with distance one between different classes.

\begin{theorem}\label{main}
We have $M(3)=2$. For $d\ge4$ the table gives the exact threshold.
For every admissible choice of centers and every $P$ of degree
$m=M(d)-1$ in these rows, $\mathcal D$ is nonempty if and only if
the distances have the indicated form, up to relabeling. In that
case the last column gives the entire difference set.
\[
\begin{array}{c|c|c|c}
 d&M(d)&\text{zero class sizes at the last failure}&
       \mathcal D\text{ there}\\ \hline
 4&5&2,2&\{13\}\\
 6&18&3,3&\{70\}\\
 5\text{ or }d\ge7&(d-2)^2&d-1,1&\{2m+d-2\}
\end{array}
\]
In each case the unique missing degree belongs to $\N_3$.
Centers in $\Z[S]$ and $P=T^m$ suffice for sharpness.
\end{theorem}

The obstruction comes from two bounds. Let $\kappa$ be the minimum
row sum of $w$ and put $\tau=(d-1)(d-2)$. Binary values cover every
integer from $m\kappa+\tau$ onwards. Below this tail, for $d\ge5$
and $2m\ge\tau$, a missing degree must be at least $m(\kappa+1)$. Interpolation forces a cut with at least two vertices
on each side, and its weight is at least $\kappa+1$. Since
$m\kappa+\tau\le m(\kappa+2)$, only cuts of weight $\kappa+1$
can matter. The excess over $m(\kappa+1)$ is controlled by the
powers $1,T,\ldots,T^{m-1}$ in the substitution basis.
For two triples at distance one this excess has to be even. This accounts for
the late sextic failure.

Section~\ref{basic} proves the two degree bounds needed for the
reduction. Section~\ref{cut} classifies the relevant cuts.
Theorems~\ref{band} and~\ref{allfour} determine the entire difference
set in the range above and for every quartic, respectively.
Section~\ref{end} deduces Theorem~\ref{main} and proves that equality
can fail at the next degree for every $d\ge6$.

\paragraph{Related work.}
Ziegler studied cubic Thue equations over function fields
\cite{Zi} and splitting-type equations with a dominant parameter
\cite{ZiHigher}. Fuchs, Jurasi\'c and Paulin \cite{FJP} treated the
quartic with centers $0,1,-1,S$ and nonzero constant right-hand
side. Fuchs and Jadrijevi\'c \cite{FJ} imposed a degree bound on the
right-hand side in a different quartic family. For height bounds
in norm form equations under nondegeneracy hypotheses see Mason
\cite{Mason} and Ga\'al \cite{Gaal}. Here the right-hand side varies
and the comparison is between sets of degrees after excluding
the original order.

Section~2 of Chen's preprint \cite{Chen} allows the same
general hypotheses on the centers. We recall the local calculation
of Lemma~2.1, use the exchange step in the proof of Lemma~2.2 and
use the degree vectors of the units in Proposition~2.3. We do not
need the assertion that these units generate all units modulo
constants.

Four related manuscripts share parts of the argument. The reduction
by units appears in \cite{OneVal}, and the binary realization
and closest-branch formulas are special cases of \cite{Binary}.
The full-basis study \cite{PB} includes the binary tail, redundancy
of the last coordinate (hence the cubic equality), a quartic gap
and the full spectrum for one moving center. The chain problem
in \cite{Chains} maximizes the number of strict inclusions over
centers and substitution degrees. We fix the first two coordinates
and determine the last degree at which any inclusion can be strict.
All arguments needed here are included below.

\section{Degrees, binary constructions and a cut}\label{basic}
Set $\tau=(d-1)(d-2)$, $U_i=\beta-a_i$ and
\[
 s_i=\sum_j w_{ij},\quad \kappa=\min_i s_i,\quad
 W=mw,\quad K_i=ms_i,\quad K=m\kappa.
\]
For a set $J$ use $U_J=\prod_{i\in J}U_i$ and
$w(i,J)=\sum_{j\in J} w_{ij}$. We write $v_i$ for Laurent degree
at branch $i$ in the parameter of the order in use, with
$\deg 0=-\infty$. Polynomial degree gives
$w_{ij}\le\max(w_{ik},w_{kj})$.
Zero classes have identical rows within each class and all
cross distances are positive. In particular the positive graph
is connected and $\kappa\ge1$.

\paragraph{Local formulas.}
Put $z=1/S$ and $X=a_i+z^{s_i}Y$. In the product the factor
$z^{s_i}$ cancels the powers $z^{-w_{ij}}$ from the other factors.
The reduction modulo $z$ is $1+cY$ for some $c\ne0$. The simple root lifts to a Laurent
series and defines $\beta_i$ with $\deg_S(\beta_i-a_i)=-s_i$.
For $j\ne i$ both $\beta_i-\beta_j$ and $\beta_i-a_j$ have
degree $w_{ij}$. Substitution multiplies these degrees by $m$ since the leading
term of a Laurent series stays dominant. We use the same branch
labels after composition with $P$.
The polynomial is irreducible over either rational function
field. In fact a nontrivial proper monic factor would be
polynomial by integrality and would select a subset of branches.
Evaluate at a center outside the subset joined to it by a
positive edge. The resulting polynomial has positive degree and
divides one, a contradiction.

The $U_i$ are old units since their product is $-1$.
Multiplying by an old unit acts invertibly on the power basis
over $\C[S]$ and preserves primitivity, newness and $N$.
If $\Delta$ is the Laplacian of $W$, the degrees of $U_i$
upstairs form column $i$ of $-\Delta$. Write $v_i$ for the degree
in $S$ on a column and in $T$ on the whole element. Successive
cancellation of leading terms by $P(T)^kT^j$, $0\le j<m$,
gives a basis $1,T,\ldots,T^{m-1}$ over $\C[P]$ since the degrees
$mk+j$ are all distinct. Applying this to each coordinate of
$u\ne0$ gives the unique expansion
\begin{equation}\label{columns}
 u=\sum_{j=0}^{m-1}T^j A_j,\quad A_j\in A_0,\quad
 b_i=v_i(u)=\max_j\{m v_i(A_j)+j\},\quad N(u)=\sum_i b_i.
\end{equation}
Indeed the finite entries of the maximum have distinct residues.
In particular $u$ is new precisely when some column with positive
index is nonzero. The sum of the downstairs degrees of any
nonzero column is nonnegative, being a polynomial norm degree.
The same observation holds upstairs.

\begin{lemma}[Binary degrees]\label{binary}
For each $i$ and $L\ge1$ we have
\begin{equation}\label{bins}
 [K_i+(d-1)L,K_i+dL]\subseteq\N_2,\qquad
 [K_i+\tau,\infty)\subseteq\N_2 .
\end{equation}
All intervals in this paper are integral.
For a primitive new binary element $X-\beta Y$ put $L=\deg_T Y$.
Choose $i$ giving $e=\min_k\deg_T(X-\beta_k Y)$. Then
\begin{equation}\label{closest}
 N=e+\sum_{j\ne i}\max(e,L+W_{ij}),\qquad
 e+L\ge1,\qquad e<0\ \Longrightarrow\ L\ge K_i .
\end{equation}
\end{lemma}
\begin{proof}
Take $Y\notin\C[P]$ of degree $L\ge1$, for example
$T^L+\lambda T$. At most one $\lambda$ gives an old polynomial
since $T\notin\C[P]$, and for $L=1$ we also avoid $\lambda=-1$.
For $0\le e\le L$ let
$X=[\beta_iY]_++Z$, where the bracket denotes polynomial part
in $T$ and $Z$ is general of degree $e$. At $i$ the degree is $e$,
elsewhere it is $L+W_{ij}$. Ties exclude finitely many leading
coefficients. Avoid also $X(t)=0$ at the finitely many roots
$t$ of $Y$. These are simultaneous proper affine exclusions,
also for constant $Z$. Thus the degree is $K_i+(d-1)L+e$. The next left endpoint
minus the current right endpoint is $d-1-L$, so the intervals
join from $L=d-2$ onwards.

For necessity, $Y\ne0$ by primitivity and newness. Minimality of
$e$ prevents a drop at equality in the maximum in \eqref{closest}.
Expand $X,Y$ in columns $X_j,Y_j$ as in \eqref{columns}. Some
minor $X_jY_k-X_kY_j$ is nonzero. Otherwise all columns are
multiples of a single primitive pair over $\C[S]$, with polynomial
multipliers by B\'ezout. The combined multiplier must be constant
by primitivity upstairs, contradicting newness. Subtract $\beta_i$
times the second row from the first. By \eqref{columns},
$m v_i(X_j-\beta Y_j)\le e-j$ and $m\deg_S Y_j\le L-j$.
For the nonzero minor, $j+k\ge1$ and
\[
 0\le m\deg_S(X_jY_k-X_kY_j)\le e+L-j-k.
\]
Finally if $e<0$ and $L<K_i$, the polynomial $X-a_iY$ has
negative degree, hence vanishes. This contradicts the nonzero minor.
Independently of the sign of $e$, summing the lower bounds
$L+W_{ij}$ for $j\ne i$ and using $e+L\ge1$ gives
\begin{equation}\label{cost}
 N\ge K_i+(d-2)L+1 .
\end{equation}
\end{proof}

The polynomial part in the binary construction matters even at a
constant center. For $0,2,3,5,S$ and $P=2T^2-3T+7$, the branch
at zero starts with $-T^{-2}/60$. For $Y=T^3+3T$ the choice
$X=14$ therefore gives error degree one and norm degree $15$.
Taking $X=[\beta_iY]_++14$ at this branch gives error degree zero
and norm degree $14$. In the latter case the scalar polynomial is
$14-T/60-1/40$, which has no common zero with $Y$.

\paragraph{Interpolation and exchange.}
Over either parameter take a nonzero polynomial $H$ of degree
$r<d$ in the generator, with polynomial coefficients.
Write $b_i=v_i(H)$ and use $D_{ij}$ for the distances in that
parameter. On any set $F$ of $r+1$ vertices,
\begin{equation}\label{interp}
 [X^r]H=\sum_{i\in F}\frac{H(\beta_i)}
                   {\prod_{j\in F\setminus\{i\}}(\beta_i-\beta_j)} .
\end{equation}
Thus some $i\in F$ has $b_i\ge\sum_{j\in F}D_{ij}$, since
the left side has nonnegative degree. Following the exchange
in \cite[proof of Lemma~2.2]{Chen}, choose $F$ maximizing
$\sum_{i<j,\ i,j\in F}D_{ij}-\sum_{i\in F} b_i$.
For the index $i$ just found set $J=F\setminus\{i\}$. Replacing
$i$ by any $k\notin J$ gives
\begin{equation}\label{exchange}
 b_k-\sum_{j\in J}D_{kj}\ \ge\
 b_i-\sum_{j\in J}D_{ij}\ \ge\ 0 .
\end{equation}
This also holds for $r=0$. No primitivity or sign condition on
the vector is needed.

\begin{lemma}[Reduction to one cut]\label{reduce}
Put $E=\sum_{i<j}W_{ij}$. Suppose $n\in\mathcal D$ and $n<E$.
Then a primitive new representative of degree $n$ has branch
degrees $0\le b_i<K_i$ after multiplication by a suitable old
unit. Its reduced polynomial in the generator has degree
$2\le p\le d-2$. For some $J$ of size $p$ we have
\begin{equation}\label{cutvector}
 x_i=\begin{cases}0&i\in J,\\w(i,J)&i\notin J,\end{cases}
 \quad c=\sum_i x_i,\qquad b_i=mx_i+\delta_i,\qquad \delta_i\ge0 .
\end{equation}
Here $c$ is the weight of the cut downstairs.
\end{lemma}
\begin{proof}
We give the translation argument from \cite{OneVal,PB,Chains}.
Multiplication by products of the $U_i$ and their inverses
realizes every translate by $\Delta\Z^d$. First minimize
$\sum_i\max(0,-b_i)$ among these translates. Its minimizers
form a finite set of integer vectors because their sum of entries
is fixed and the negative parts are bounded.

Suppose some minimizer has a negative entry at $q$. Fix $q$,
and among the minimizers negative there choose one minimizing
$\sigma^t b$, where $\Delta\sigma=\one-d e_q$ and $e_q$ is a
coordinate vector. Such a $\sigma$ exists by connectivity.
Starting at $F=\{q\}$, add any vertex $i$ outside $F$ with
$b_i<mw(i,F)$. If the complement $I$ is nonempty when this
stops, translate to $b-\Delta\one_I$. On $I$ the result is
nonnegative and on $F$ no entry decreases. Unless the negative
mass drops, the entry at $q$ stays negative and the second
objective drops by $|I|$, a contradiction. Hence the procedure
orders all vertices. Each initial segment $F$ satisfies
$b_i<mw(i,F)$ for every $i\in F$. Taking the first $r+1$
vertices, where $r$ is the current degree in the generator,
contradicts \eqref{interp}. This proves nonnegativity.

Now fire a single vertex $i$ whenever $b_i\ge K_i$, by multiplying
by $U_i$. This preserves nonnegativity. Treat $W_{ij}$ as the
number of parallel edges, as in the graph divisor interpretation
\cite{BN}. We recall the edge-count argument
\cite{BLS,KT}. In an infinite play a vertex that fires infinitely
often forces each positive neighbor to do so, since every entry
is bounded by $n$. By connectivity a finite prefix includes
every vertex. At its end each edge contributes a chip still
present at the endpoint whose last firing was earlier.
This gives $n\ge E$. Thus the play terminates with $b_i<K_i$
for all $i$. Interpolation on all $d$ branches rules out degree
$d-1$ in the generator, and $n\notin\N_2$ rules out degree
at most one. Apply \eqref{exchange} upstairs to obtain
\eqref{cutvector}.
\end{proof}

In degree three, $E$ is a multiple of $m$ strictly exceeding $K$
since $2E\ge3K$. By \eqref{bins} any missed degree is below
$K+2\le E$. Lemma~\ref{reduce} would require $2\le p\le1$.
This proves the cubic assertion.

\begin{lemma}[The residue above the cut]\label{res}
Let $u$ be any new element of degree at most $|J|$ in the
generator, for a nonempty proper set $J$. Suppose its branch
degrees satisfy \eqref{cutvector} and put
$u_0=N(u)-mc=\sum_i\delta_i$. Throughout this lemma assume
$\delta_i<m$ for every $i$, as holds in particular if $u_0<m$.
Then $u_0>0$ and for the highest nonzero column index $t$ we have
\begin{equation}\label{residue}
 1\le t<m,\qquad (d-c)t\le u_0\le dt .
\end{equation}
If, in addition, each side of the cut meets at least two zero classes, then
\begin{equation}\label{sides}
 u_0=|J|a+(d-|J|)b,\qquad 0\le a,b<m
\end{equation}
for integers $a,b$.
\end{lemma}
\begin{proof}
By \eqref{columns} any nonzero column satisfies
\begin{equation}\label{floor}
 v_i(A_j)\le x_i+\left\lfloor\frac{\delta_i-j}{m}\right\rfloor .
\end{equation}
This inequality itself needs no strict bound. With $\delta_i<m$
all these degrees are at most $x_i$, and $\delta_i$ is the largest
column index attaining $x_i$ there.
The total deficit $\sum_i(x_i-v_i(A_t))$ is at most $c$ by
nonnegativity of the norm degree. At least $d-c$ vertices
therefore have $\delta_i=t$. To exclude $u_0=0$ even when $c\ge d$,
apply \eqref{exchange} downstairs to $A_t$. It yields a set
$J'$ of its reduced degree with $v_i(A_t)\ge w(i,J')$ off $J'$.
For $u_0=0$ we would have $v_i(A_t)<x_i$ everywhere. This
forces $J\subseteq J'$ and then contradicts the inequality at
any vertex outside $J'$.

For the second assertion all columns have generator degree at
most $p=|J|$, by uniqueness of expansion. Interpolate a column
on $J$ and one outside vertex. Its coefficient of $X^p$ has
degree at most zero by the bounds $x_i$, hence is constant.
Subtract that constant times $U_J$. The remainder has degree
less than $p$ and is bounded by zero at all points of $J$.
If its degree is $q>0$, interpolate on $q+1$ of them containing
a positive edge. Every denominator then has positive degree
since the selected points meet two zero classes. This is
impossible, so the remainder is constant. Thus the columns
are $\alpha_j U_J+\gamma_j$ for complex constants. The degrees of
$U_J$ are strictly negative on $J$ and strictly positive off $J$.
Indeed the degree at $i\in J$ is $-w(i,J^c)$ and the degree at
$i\notin J$ is $w(i,J)$. Hence $\delta_i$ on $J$ is the
largest $j$ with $\gamma_j\ne0$, and off $J$ it is the largest
$j$ with $\alpha_j\ne0$. Both maxima exist by \eqref{cutvector}
and the strict bounds. This proves \eqref{sides}.
\end{proof}

\begin{example}\label{counter}
The strict coordinate bound in Lemma~\ref{res} cannot be
relaxed to $\delta_i\le m$ in \eqref{sides}. Take $d=8$,
$P=T^4$ and centers $0,1,2,3,S,S+1,S+2,S+3$. The monic new
quadratic $\beta(\beta-S)+\beta+T$ has vector
$(1,4,4,4,4,4,4,4)$, so $n=29<E=64$.
It has no binary counterpart. Indeed \eqref{closest} reads
$N=e+3\max(e,L)+4\max(e,L+4)$.
Negative error would require $L\ge16$ and give $N\ge17+6L$.
For $0\le e\le L$ we would need $13\in[7L,8L]$, and for
$e\ge L$ the degree is divisible by four.
The vector is already stable. In the maximizing-set argument
the triple of centers $0,1,S$ attains $8-9=-1$, since any
triple has internal weight at most eight and degree sum at least
nine. Deleting the vertex $1$ gives $J$ corresponding to $0,S$.
Both sides meet both classes. Here $c=6$ and the surplus
is $1+4=5$, which cannot equal $2a+6b$.
\end{example}

\section{Cuts within one unit of the minimum row sum}\label{cut}
In the terminology of restricted edge-connectivity
\cite{UV}, deleting a restricted cut must leave no isolated
vertices. Here we impose only a cardinality constraint on each
side, the convention of non-singleton cuts, cf.\ \cite{GNT}.
A whole side may consist of mutually zero-distance
vertices, as in the first line of the next table.

\begin{lemma}\label{near}
Suppose $d\ge5$. A cut into sides of sizes at least two has
weight $c\ge\kappa+1$. If $c=\kappa+1$, all positive distances
are one, and the possibilities are as follows.
\[
\begin{array}{c|c|c|c|c}
 d&\text{zero classes}&\text{side sizes}&\kappa&c\\ \hline
 d\ge5&(d-1,1)&2,d-2&1&2\\
 5&(3,2)&2,3&2&3\\
 5&(2,2,1)&2,3&3&4\\
 6&(3,3)&2,4&3&4
\end{array}
\]
In the last three lines each side meets at least two zero classes.
\end{lemma}
\begin{proof}
Assume $c\le\kappa+1$. Put $D=\max w_{ij}\ge1$ and partition
the vertices by $w_{ij}<D$ into top classes. For either side $H$
and $i\in H$,
\begin{equation}\label{diff}
 1\ge c-s_i=\sum_{j\in H\setminus\{i\}}(w(j,H^c)-w_{ji}).
\end{equation}
If $H$ is contained in one top class and $q$ points lie outside
that class, every summand is at least $(q-1)D+1$.
Thus $|H|=2$, $q=1$ and $c=\kappa+1$. Equality for each choice
of $i$ forces the two vertices to be at distance $D-1$, and
both to have distance zero to every vertex of their class on
the other side. Such a vertex exists, so $D-1=0$. This is
the first line.

Otherwise write the sides as $A,B$ with $2\le a=|A|\le b=|B|$,
so $b\ge3$. Each side meets at least two top classes. Every vertex sees
a crossing edge of weight $D$, so all summands in \eqref{diff}
are nonnegative. For $j\in A$ let
$q_j$ count the points in $B$ outside its top class.
Taking any $i\in A$ distinct from $j$ gives $(q_j-1)D\le1$.
For $j,k\in A$ in different classes, $q_j+q_k\ge b$.
As these counts are integers we must have $D=1$, $b\le4$
and at least one $q_j=2$, giving $c=\kappa+1$.

For $b=4$ every class represented in $A$ has at least two
points in $B$, so exactly two such classes occur, twice each
in $B$. All $q_j=2$, so \eqref{diff} gives $a-1\le1$ and $a=2$.
For $b=3$ we cannot have $a=3$. Indeed at most one point of
$A$ could have $q_j=2$, by choosing the remaining point in
\eqref{diff} if there were two. The two or more points with
$q_j=1$ must belong to the same class since it contains two
points of $B$. At one of these points \eqref{diff} counts
one from its classmate and $2-1=1$ from the point in a
different class, a contradiction. Thus $a=2$. Each of its two classes occurs
in $B$ and the third point of $B$ supplies the two five-vertex
possibilities.
\end{proof}

All four lines really occur. Writing letters for zero classes
and using distance one between letters, examples are two leaves
of a star against the rest, $AB\mid AAB$, $AB\mid ABC$, and
$AB\mid AABB$. In particular the stronger claim that every
near-minimum cut comes from a star would fail already in degree five.

\section{All missed degrees for large substitutions}\label{large}
In this section $d\ge5$ and $2m\ge\tau$. We call the first
line of Lemma~\ref{near} a \emph{star of weight one}.
A translation of all centers by the same polynomial induces an
invertible triangular change of coordinates over $\C[S]$ in
every layer. Thus for this star we can take $d-1$ constant centers
and one linear center. Define
\[
 \mathcal B(m)=\bigcup_{z\ge1}[m+(d-1)z,m+dz],\qquad
 \mathcal Q(m)=\bigcup_{1\le t<m}[2m+(d-2)t,2m+dt].
\]
\begin{theorem}\label{band}
In the stated range all differences $\mathcal D$ are already
attained in $\N_3$. They are given as follows.
\begin{enumerate}
\item For a star of weight one, $\N_2=\mathcal B(m)$ and
$\mathcal D=\mathcal Q(m)\setminus\mathcal B(m)$.
\item For $d=6$ with two zero classes of size three at distance one,
\[
 \mathcal D=\{3m+q:q\in\{13,14,19\},\quad q>m,\quad
                  q\equiv m\pmod 2\}.
\]
\item In all other cases $\mathcal D=\varnothing$.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose $n\in\mathcal D$. Lemma~\ref{binary} gives
\[
 n<K+\tau\le m(\kappa+2).
\]
The downstairs total edge weight $E/m$ is an integer at least
$d\kappa/2>\kappa+1$. Thus $n<E$. Lemmas~\ref{reduce}
and \ref{near} force $c=\kappa+1$. We have
\begin{equation}\label{bandwidth}
 n=m(\kappa+1)+u_0,\qquad 0\le u_0\le\tau-1-m<m.
\end{equation}
Lemma~\ref{res} applies, leaving only the rows in the table.

\paragraph{The star.}
The intervals $\mathcal B(m)$ are binary by \eqref{bins}.
It suffices to test necessity below $m+\tau$, since the intervals
already include this tail. In \eqref{closest}, a negative $e$
would give $N\ge K_i+(d-2)L+1$ with $L\ge K_i\ge m\ge d-1$.
For $e\ge0$ the moving center cannot minimize the error, since
$(d-1)m\ge m+\tau$. At a constant center the formula reads
\[
 N=e+(d-2)\max(e,L)+\max(e,L+m).
\]
We cannot have $e\ge L+m$ below the tail, as then $N=de\ge dm$.
For $e\le L$ set $z=L$, and otherwise set $z=e$.
In either case $z\ge1$ by $e+L\ge1$ and $N$ belongs to the
indicated interval of $\mathcal B(m)$.

In particular the full spectrum of a star, also determined by
a different method in \cite{PB}, can be compared directly with
these intervals. Now $c=2$, so \eqref{residue} proves that every missed degree
lies in $\mathcal Q(m)$. To realize its intervals, take two
constant vertices $1,2$ and a general linear combination of
\[
 T^t U_1U_2,\qquad T^{t-\epsilon_1}U_2,\qquad
 T^{t-\epsilon_2}U_1,\qquad 1,\qquad
 0\le\epsilon_i\le t<m,\quad t\ge1.
\]
At the two marked vertices the maxima are $t-\epsilon_i$,
at the other constants they are $t$, and at the moving vertex
the maximum is $2m+t$. Avoid the finitely many hyperplanes of
leading cancellation, including that of the quadratic coefficient.
The latter coefficient is a nonzero multiple of $T^t$ and makes
the element new. The free constant also prevents common coordinate
vanishing at $T=0$, so the element is primitive. The sum is
$2m+dt-\epsilon_1-\epsilon_2$. Since the two deductions independently
range from $0$ to $t$, this fills the claimed interval.

\paragraph{The two other five-vertex cases.}
Here $m\ge6$ and $c=3$ or $4$. By \eqref{sides} and $u_0>0$
we have $u_0\ge2$. Thus
$8\le n-K=m+u_0\le11$. The values $8,9,10$ above $K$ are
binary by \eqref{bins} with $L=2$. For a minimum row $i$
let $l$ denote its zero class size, either two or three.
Take
\[
 T U_i+T^{1+6/l}+1.
\]
This is primitive and new since its linear coefficient is $T$
and its value at $T=0$ is one. The $l$ entries in that class
are $1+6/l$, the others $m+1$. Their sum is $K+11$.

\paragraph{Two triples.}
Now $m\ge10$, $K=3m$ and $c=4$. The two sides have sizes two
and four. By \eqref{sides}, $u_0$ is positive and even. Hence
\[
 n=3m+q,\qquad m+2\le q\le19,\qquad q\equiv m\pmod2 .
\]
Conversely each such $q$ is attained by $T^{(q-m)/2}+U_iU_j$
with one vertex from each class. The exponent lies between $1$ and $4<m$, so the monic
quadratic is primitive and new. Its four unmarked
degrees are $m$, and the two marked degrees equal the exponent.

For binary representatives the formula is
\[
 N=e+2\max(e,L)+3\max(e,L+m).
\]
If $e<0$ then $L\ge3m$ and \eqref{cost} puts $N$ in the tail. For $0\le e\le L$
the possible offsets $N-K$ lie in $[5L,6L]$, and \eqref{bins}
realizes these intervals for $L\ge1$. For $L\le e<L+m$
the offset is divisible by three. Larger $e$ give $N\ge6m$.
In $[12,19]$ the intervals already cover $12,15,16,17,18$,
including all multiples of three. This leaves exactly the three
offsets in the statement.
\end{proof}

\section{Quartics at every substitution degree}\label{quartic}
Here $D$ denotes the \emph{upstairs} diameter $\max W_{ij}$.
This distinction matters when the centers already have nonlinear
differences.

\begin{theorem}\label{allfour}
For $d=4$, $\mathcal D=\{K+5\}$ precisely in the following cases.
\begin{enumerate}
\item There are two zero classes of size two and $D\in\{2,3,4\}$.
\item The zero classes have sizes three and one and $D=3$.
\end{enumerate}
Otherwise $\mathcal D=\varnothing$. In both exceptional cases
$K+5\in\N_3$.
\end{theorem}
\begin{proof}
We first record the needed cut facts directly. Every cut
into pairs has upstairs weight at least $K$, with equality
possible only for two zero classes of size two, each split by
the cut. Indeed if the internal weights of the two sides are
$A,B$ and their crossing weight is $C$, each column sum of
the two by two crossing matrix is at least $A$ and each row
sum at least $B$ by the strong triangle inequality. Thus
\[
 4K\le2(A+B+C)\le4C.
\]
Equality forces $A=B=C/2$, and each row and column has sum
$C/2$ with an entry at least $C/2$. The crossing matrix has
one zero in each row and column and the assertion follows.

Suppose $n$ is missed. By \eqref{bins} we have $n\le K+5$
and $n\ne K+3,K+4$. If $n\le K+2$, then $n<E$, since
$E\ge2K$ and $K=2$ would force a star with $E=6$.
Apply Lemma~\ref{reduce}. The cut weight $mc$ is at least $K$.
Equality $n=mc$ would give zero surplus, which
Lemma~\ref{res} excludes.
As $mc,K$ are multiples of $m\ge2$, we have $mc=K$.
Thus $J$ splits both pairs. For $n=K+1$ the surplus is one, so \eqref{sides} would
give $1=2a+2b$. For $n=K+2$ take $T+U_i$, of degrees
$1,1,D,D$ after relabeling. This works even if $m=2$, when the strict surplus bound
need not apply at $K+2$.
This leaves only $n=K+5$.

\paragraph{A singleton class.}
For a vertex $i$ in a singleton zero class the increments
$1,2,3,5$ above $K_i$ are all binary. For the first two use
$U_i+T$ and $U_i+\lambda T^2+T$, with $\lambda$ general to
avoid leading cancellation and membership in $\C[P]$ of the
scalar summand. For the third use \eqref{bins}. For the fifth
use $T U_i+T^2+1$, with branch degrees two at $i$ and
$1+W_{ij}$ elsewhere. In particular a minimum row in a singleton
class disposes of the case.

If the classes have sizes $2,1,1$ with the pair a minimum row,
label the pair $1,2$ and put
$A=W_{13}\le B=W_{14}$, $H=W_{34}$. Then
$K=A+B$, $E=2K+H>K+5$ since $K\ge4$ and $H\ge2$.
The three cut weights are $2K,K+H,K+H$.
A weight $2K$ strictly below $K+5$ requires $K=4$, hence
$H\le4$. A weight $K+H$ strictly below $K+5$ also forces
$H\le4$. These are all possibilities by Lemmas~\ref{reduce}
and \ref{res}. The singleton row at vertex three has
$K_3-K=A+H-B$, equal to $A$ if $A<B$ (then $H=B$)
and to $H$ otherwise. This difference lies in $\{2,3,4\}$,
so one of the increments just constructed fills $K+5$.

\paragraph{Changing the parameter for two classes.}
Translate by a center of the first class and call the new
generator $x$. All centers are then constants or $Q(S)$ plus
constants for a single nonconstant $Q$. Put $Z=Q(P(T))$.
Explicitly, take $Q=a_j-a_i$ for the chosen origin $a_i$
and a center $a_j$ in the other class.
The degree of $Z$ is $D$. Relative to $Z$ the positive distances
downstairs are one. The old order $\C[Z,x]$ is contained in
$\C[P(T),x]$, so a new element stays new. Compare the parameter
rings in \cite{FJP,Chains}. Whenever reduction is needed we first
apply Lemma~\ref{reduce} to the original problem. We then keep
the representative and its branch degrees fixed and expand it
over $\C[Z,x]$. In \eqref{cutvector}, $mx_i$ becomes $D y_i$,
where $y_i=0$ on $J$ and $y_i$ counts positive edges into $J$
elsewhere. The surplus does not change. Lemma~\ref{res} only
requires newness, the bound on the generator degree and the stated
bounds on the branch degrees. Whether the degree is still missing
for the smaller old order is irrelevant.

\paragraph{Three plus one.}
Here $K=D$. For $D=2$ the singleton row gives $3D+1=K+5$.
For $D\ge3$ the target $K+5$ is below $E=3D$ and every pair
cut has weight $2D$. After reduction the surplus is $5-D$,
so $D\le5$. Since $5-D<D$, apply Lemma~\ref{res} with
substitution degree $D$ and $\sum_i y_i=2$. We obtain
$5-D\ge(4-2)t\ge2$, forcing $D=3$.

For $D=3$ the degree $8$ is realized by
$1+T U_1U_2$ using two of the three vertices in the large
class. The degrees are $0,0,1,7$. The highest coefficient $T$
gives newness and the value at $T=0$ gives primitivity.
A binary representative with least error at the singleton
would have $N\ge e+3(L+3)\ge10$. At a vertex of the triple,
\[
 N=e+2\max(e,L)+\max(e,L+3).
\]
If $e<L$, the equation $3L+e=5$ with $e+L\ge1$ gives
$L=2,e=-1$, contradicting $L\ge3$ for a negative error.
If $L\le e<L+3$, the equation $3e+L=5$ has no solution
in that range. If $e\ge L+3$, then $N\ge12$.

\paragraph{Two plus two.}
Here $K=2D$. The binary spectrum always misses $2D+5$.
Indeed $N=e+\max(e,L)+2\max(e,L+D)$ is even for $e\ge L$.
Otherwise $3L+e=5$ again gives $L=2,e=-1$, now contradicting
$L\ge2D$.

For $D\le4$ use the translated centers $0,c,Z,Z+g$ with
$c,g\in\C^\times$. Put $V=x(x-Z)$ and choose
$\lambda\notin\{0,-g\}$.
\[
 \begin{array}{c|c|c|c}
 D&\text{representative}&\text{branch degrees}&N\\ \hline
 2&V+Tx+T&(1,2,3,3)&9\\
 3&V+Tx+1&(0,3,4,4)&11\\
 4&V+\lambda x+T&(1,4,4,4)&13
 \end{array}
\]
These quadratics are primitive by monicity. In the first two
rows $T-Z$ is a new coefficient and in the third the constant
coefficient is $T$. The fourth branch in the last row uses
$g+\lambda\ne0$.

For $D\ge5$ the target $2D+5$ is below $E=4D$.
Lemma~\ref{reduce} gives a mixed pair $J$, since the other
cut has weight $4D$. Numbering the two vertices of $J$ first,
the degrees are
\[
                  (0,0,D,D)+\delta,\qquad
                  \delta_i\ge0,\quad\sum_i\delta_i=5 .
\]
Expand now over $\C[Z,x]$. Both sides meet both classes.
If each $\delta_i<D$, \eqref{sides} gives $5=2a+2b$, impossible.
Otherwise $D=5$ and one vertex carries the entire surplus.
For any nonzero column of index $j>0$, \eqref{floor} with
modulus $D$ bounds the degrees by $(0,0,1,1)$, strictly at the
three vertices of zero surplus. Their sum is at most $2-3<0$,
contradicting polynomiality of the column norm. Such a column
must exist by newness. This completes the classification.
\end{proof}

\section{The final failure and nonmonotonicity}\label{end}
\begin{proof}[Proof of Theorem~\ref{main}]
The cubic case follows from Lemma~\ref{reduce}. In degree four
the positive upstairs distances are multiples of $m$.
Theorem~\ref{allfour} therefore gives stabilization at five and
exactly the stated failure at four.

Let $d\ge5$ and $H=(d-2)^2-1=(d-1)(d-3)$. We have $2H\ge\tau$.
For a star of weight one the least member of $\mathcal Q(m)$
is $2m+d-2$. For $m\ge H+1$ it is at least $m+\tau$.
At $m=H$ it is $m+\tau-1$. This is missing from $\mathcal B(m)$,
since the interval for $z=d-3$ ends at $m+\tau-2$ and the next
starts at $m+\tau$. All larger integers are binary.
At the missing degree one can use $1+T U_1U_2$ on two
constant centers. This proves the asserted threshold and
classification outside degree six by Theorem~\ref{band}.

For $d=6$ the star is already binary at every $m\ge16$.
In the two-triple case of Theorem~\ref{band} the offset $q$
must be at least $m+2$ and at most $19$, so the last failure
is $m=17$, $q=19$, giving $70$.
For instance, use $0,1,2,S,S+1,S+2$ and $T+\beta(\beta-S)$.
For the quartic take $0,1,S,S+1$ and $\lambda=1$ in the
last row of the construction in Section~\ref{quartic}. The general star
can use $0,1,\ldots,d-2,S$. This proves all assertions.
\end{proof}

\begin{corollary}\label{nonmono}
For each $d\ge6$ there are substitution degrees $m<m'$ such
that every configuration has binary equality at $m$ but some
configuration fails at $m'$. Even the same centers can be used.
\end{corollary}
\begin{proof}
In degree six the star has stabilized at $16$. For the two triples
the only possible offset at $m=16$ would be $19$, of the wrong
parity. Thus all centers give equality there, whereas two triples
fail at $17$. For $d\ge7$
use $m=H-3$ and $m'=H-2$, with $H$ as above. Both lie in
the range of Theorem~\ref{band} since
$2(H-3)-\tau=(d-1)(d-4)-6\ge0$. Only the star needs testing.
At $m=H-3$ the interval for $t=1$ in $\mathcal Q(m)$ is
$[m+\tau-4,m+\tau-2]$, contained in
$[m+\tau-(d-1),m+\tau-2]$, the interval of $\mathcal B(m)$
for $z=d-3$. The remaining intervals start
at or above $m+\tau$ since $d-2\ge5$. At $m'$ the first
interval reaches the missing integer $m'+\tau-1$ instead.
\end{proof}

In particular the least substitution degree giving equality
for every configuration need not be the eventual threshold.
The two-triple obstruction in degree six also illustrates why
one must allow several moving centers when seeking a uniform bound.

\paragraph{Use of AI tools.}
OpenAI Codex (GPT-6, desktop application, 29 December 2026)
assisted with checking mathematical arguments, comparing related
drafts, locating references and preparing verification code.
It drafted the revised abstract and introduction and contributed
text and proof revisions throughout, including the exchange
argument and the change of parameter for quartics. Earlier drafts
also underwent AI-assisted review. The finite tests are independent
checks and are not assumptions of the proofs. The manuscript was primarily AI-generated; independent human verification of the mathematical arguments is not claimed.


\begin{thebibliography}{99}\raggedright
\bibitem{BN} M. Baker and S. Norine,
\href{https://doi.org/10.1016/j.aim.2007.04.012}{Riemann--Roch and
Abel--Jacobi theory on a finite graph},
Adv. Math. 215 (2007), 766--788.
\bibitem{BLS} A. Bj\"orner, L. Lov\'asz and P. W. Shor,
\href{https://doi.org/10.1016/S0195-6698(13)80111-4}{Chip-firing games on graphs},
European J. Combin. 12 (1991), 283--291.
\bibitem{Chen} P. Chen,
\href{https://aixiv.online/html/2612.10221v1}{Split Thue equations with
strictly increasing degrees and a diameter criterion for units},
preprint, aiXiv:2612.10221v1 [math.NT], 24 December 2026.
\bibitem{FJ} C. Fuchs and B. Jadrijevi\'c,
\href{https://doi.org/10.1017/S0305004107000217}{On a parametric family of
Thue inequalities over function fields},
Math. Proc. Cambridge Philos. Soc. 143 (2007), 9--23.
\bibitem{FJP} C. Fuchs, A. Jurasi\'c and R. Paulin,
\href{https://doi.org/10.1007/s00605-015-0864-y}{Elementary resolution of
a family of quartic Thue equations over function fields},
Monatsh. Math. 180 (2016), 205--211.
\bibitem{Gaal} I. Ga\'al,
\href{https://doi.org/10.4064/aa-51-1-61-73}{Inhomogeneous norm form
equations over function fields}, Acta Arith. 51 (1988), 61--73.
\bibitem{GNT} M. Ghaffari, K. Nowicki and M. Thorup,
\href{https://doi.org/10.1137/1.9781611975994.77}{Faster algorithms for
edge connectivity via random $2$-out contractions},
Proc. 2020 ACM--SIAM Symposium on Discrete Algorithms, SIAM,
2020, 1260--1279.
\bibitem{KT} V. Kiss and L. T\'othm\'er\'esz,
Chip-firing games on Eulerian digraphs and NP-hardness of computing
the rank of a divisor on a graph,
\href{https://doi.org/10.1016/j.dam.2015.04.030}{Discrete Appl. Math.
193 (2015), 48--56}.
\bibitem{Mason} R. C. Mason,
\href{https://doi.org/10.1016/0022-314X(86)90069-7}{Norm form equations I},
J. Number Theory 22 (1986), 190--207.
\bibitem{UV} N. Ueffing and L. Volkmann,
\href{https://combinatorialpress.com/ars-articles/volume-066-ars-articles/restricted-edge-connectivity-and-minimum-edge-degree/}{Restricted edge-connectivity and minimum edge-degree},
Ars Combin. 66 (2003), 193--203.
\bibitem{Zi} V. Ziegler,
\href{https://doi.org/10.5802/jtnb.587}{Thomas' conjecture over function fields},
J. Th\'eor. Nombres Bordeaux 19 (2007), 289--309.
\bibitem{ZiHigher} V. Ziegler,
\href{https://doi.org/10.1216/RMJ-2010-40-2-723}{On Thue equations of
splitting type over function fields},
Rocky Mountain J. Math. 40 (2010), 723--747.
\bibitem{Binary} \emph{The degree spectrum of primitive values
after polynomial substitution}, related manuscript, Sect.~2 and Sect.~5.
\bibitem{Chains} \emph{The longest strict chain of primitive
norm-degree spectra in split polynomial orders}, related manuscript,
Sects.~1--3, 5 and 8.
\bibitem{PB} \emph{Primitive norm degrees in a power basis
after polynomial substitution}, related manuscript, Sects.~2--6.
\bibitem{OneVal} \emph{Small norms and unit bases in split orders
over a valued domain}, related manuscript, Sect.~2.
\end{thebibliography}
\end{document}